\documentclass[10pt,a4paper]{article}
\usepackage[inner=25mm,outer=25mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor,fancyhdr,array}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,57,79}
\definecolor{link}{RGB}{12,82,104}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={A square-root law for anticoherent states},pdfauthor={},
pdfsubject={Largest order and dimension of anticoherent states and subspaces}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}\newcommand{\ii}{\mathrm i}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}}{}#1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ket}[1]{|#1\rangle}\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ip}[2]{\langle #1|#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\V}{\mathcal V}
\newcommand{\fall}[2]{#1^{\underline{#2}}}
\newcommand{\jj}{j_{1,1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} A square-root law for anticoherent states\par}
\end{center}
\begin{abstract}
A pure state of spin $N/2$ is anticoherent to order $t$ if its first $t$ spin
moments do not depend on the direction. Let $t(N)$ be the largest order of a
pure state. Numerical work suggested that $t(N)$ grows like $\sqrt N$. We prove
\[
 \tfrac1{16}\sqrt N-1<t(N)\le\sqrt{4N+1}-2\qquad\text{for every }N\ge1 .
\]
The lower bound says that states of order $t$ exist for all $N\ge256\,t^2$. The
proof is constructive. The upper bound is equivalent to
$N\ge\lfloor(t+2)^2/4\rfloor$, with equality only for $t=1,2,3,5$, where the
state is unique up to rotation.
More generally, for symmetric states of $N$ systems with $q$ levels the
largest dimension of a subspace that is anticoherent to order $t$ is
$(N/t^2)^{q-1}$ up to factors that depend only on $q$. For $q=2$ the upper bound is due to Barg. So permutation-invariant codes can be taken pure
at the cost of a constant factor, and the square-root law holds for every $q$.
For spins linear programming gives $N\ge(0.2724-o(1))\,t^2$. These theorems are proved in Lean. Exact certificates from
semidefinite relaxations with up to four copies of the state, together with exact existence proofs,
determine $t(N)$ for all $N\le32$ except $21,27,28,29,31$. For $N=9,15,19,22,23,25$ the upper bound on $t(N)$ is checked only by
a program in exact integer arithmetic, and Lean proves only the lower bound.
\end{abstract}

\sect{Results}

Let $N\ge1$ be an integer. In the representation $\V_N$ of spin $N/2$ with
orthonormal basis $\ket a$, $0\le a\le N$, put
\[
 J_z\ket a=(a-N/2)\ket a,\qquad J_+\ket a=\sqrt{(a+1)(N-a)}\,\ket{a+1},
\]
with zero at the upper end, $J_-=J_+^\dagger$, $J_x=(J_++J_-)/2$ and
$J_y=(J_+-J_-)/(2\ii)$. A vector $\psi\ne0$ is \emph{anticoherent to order $t$}
\cite{z} if
\begin{equation}\label{def}
 \bra\psi(\mathbf n\cdot\mathbf J)^k\ket\psi
 \quad\text{does not depend on }\mathbf n\in S^2,\qquad 1\le k\le t .
\end{equation}
Equivalently, the reduced state of any $t$ of the $N$ spins $\frac12$ is maximally mixed
on the symmetric subspace \cite{bbm}. Such states are as far as possible from spin coherent
states. They are optimal for detecting rotations about unknown axes \cite{mwg,gold}.
Let $t(N)$ be the largest order of a pure state in $\V_N$.

\begin{theorem}\label{law}
For every $N\ge1$,
\[
 \frac{\sqrt N}{16}-1<t(N)\le\sqrt{4N+1}-2 .
\]
\end{theorem}

The theorem combines two statements.

\begin{theorem}[existence]\label{exist}
For all integers $t\ge1$ and $N\ge256\,t^2$ there is a pure state of spin $N/2$ that is
anticoherent to order $t$.
\end{theorem}

\begin{theorem}[necessary condition]\label{nec}
If a pure state of spin $N/2$ is anticoherent to order $t\ge1$, then
\[
 N\ge D(t):=\Bigl\lfloor\frac{(t+2)^2}4\Bigr\rfloor .
\]
Equality is attained precisely for $(t,N)=(1,2),(2,4),(3,6),(5,12)$. In each case
the state is unique up to rotation and a scalar.
\end{theorem}

Theorem~\ref{nec} was published in \cite{own}. Since a square is $0$ or $1$ modulo $4$, the inequality $N\ge D(t)$ is the same as
$(t+2)^2\le4N+1$. So Theorem~\ref{law} follows, with $t=\lfloor\sqrt N/16\rfloor$ in
Theorem~\ref{exist}.

States of every order were known to exist if $N$ is large enough \cite{bdgm}. That
construction places weight on levels near Gauss--Legendre nodes with gaps larger than
$t$. The nodes cluster at the ends, so $N$ has to be of order $t^3$. Searches indicate that
$t(N)$ is close to $\sqrt{2N}$ \cite{bdgm,dm,mwg}, as one expects from counting
parameters. No construction with $N=O(t^2)$ was known. On the other side the bound
$t\le N/2$ of \cite{bbm} came from symmetric reductions.

The number $D(t)$ is also the bound of Delsarte, Goethals and Seidel \cite{dgs} for the
number of points of a spherical $t$-design on $S^2$, and the equality cases agree. The
four extremal states have the vertices of the tight designs as Majorana points: an antipodal
pair, a regular tetrahedron, octahedron and icosahedron. Designs with $O(t^2)$
points exist by the theorem of Bondarenko, Radchenko and Viazovska \cite{brv}. Theorem
\ref{exist} is the corresponding statement for pure states. The proofs are not related. Here
one can use superpositions with unequal weights, which makes the argument short and
the constant explicit.

\begin{theorem}\label{asy}
Let $\jj=3.8317\ldots$ be the first positive zero of the Bessel function $J_1$. Then
$\limsup_{N\to\infty}t(N)/\sqrt N\le\jj/2=1.9158\ldots$. Equivalently, order $t$ requires
$N\ge(4/\jj^2-o(1))\,t^2$ with $4/\jj^2=0.27244\ldots$.
\end{theorem}

The constant is the one in Yudin's bound for designs \cite{yu}.

\subsection*{Subspaces and more levels}
The space $\V_N$ is the symmetric part of $(\C^2)^{\otimes N}$. Let $q\ge2$,
$H_N=\Sym^N(\C^q)$ and $D_N=\dim H_N=\binom{N+q-1}{q-1}$. For $t\le N$ a \emph{$t$-body operator} is the
compression to $H_N$ of an operator $A\otimes1^{\otimes(N-t)}$ with $A$ acting on $t$ factors. We call a subspace of $H_N$ with
projection $\Pi$ anticoherent to order $t$ if
\begin{equation}\label{pure}
 \Pi\,T\,\Pi=\frac{\tr T}{D_N}\,\Pi\qquad\text{for all $t$-body operators }T .
\end{equation}
For a unit vector this says that its $t$-body marginal is maximally mixed on $\Sym^t(\C^q)$. For $q=2$ and
dimension one it is \eqref{def}. In the
language of error correction these are the pure permutation-invariant codes of distance at least $t+1$.

\begin{theorem}\label{gen}
For every $q\ge2$ there are constants $c_q,C_q>0$ with the following properties for all $N\ge t\ge1$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] A subspace of $H_N$ that is anticoherent to order $t$ has dimension at most
$D_N/D_{\lfloor t/2\rfloor}^2\le C_q(N/t^2)^{q-1}$.
\item[(b)] For every integer $K$ with $1\le K\le c_q(N/t^2)^{q-1}$ there is a subspace of dimension $K$ that is anticoherent to order $t$.
\end{enumerate}
\end{theorem}

Part (a) is a Hamming bound. For $q=2$ it was proved by Barg \cite[Section II]{barg} with the same rank count, and the extension to all $q$ is indicated there. So part (a) is not new for $q=2$.

By the theorem the largest order of a pure state is between two multiples of $\sqrt N$ for every $q$. Anticoherent subspaces of spins were introduced in \cite{pp}. They are used in the metrology of rotations \cite{scm} and
for the protection of spin states against noise \cite{cfgh}. For $q=2$ it is proved in \cite{scm} that the dimension is at most $(N-t+1)/(t+1)$, and for $t\le2$ subspaces with a dimension proportional to $N$ are constructed there. How the largest order grows with the spin for a given
dimension $K$ was not known \cite{cfgh}. By Theorem~\ref{gen} it is between two multiples of $\sqrt{N/K}$ if $N/K$ is large enough. Proposition~\ref{two} gives two-dimensional subspaces of orders up to $10$.

If $\Pi T\Pi$ is only required to be some
multiple of $\Pi$, one obtains all permutation-invariant codes of distance $t+1$. For these the order of magnitude of the largest dimension
was found recently in \cite{vm}, and in \cite{zc} for fixed $K$. It is the same. The codes in \cite{vm} come from
the convexity argument of \cite{aab}. They are spanned by superpositions of basis states with well separated occupation numbers and are not pure, and for $K=1$ the
condition is empty. Part (b) shows that purity costs only a constant factor. Its proof uses
superpositions of coherent states at separated points and an iteration in the supremum norm.

Sections~\ref{sym}--\ref{fix}
prove Theorem~\ref{exist}, Section~\ref{grid} proves Theorem~\ref{nec}, and
Section~\ref{lev} proves Theorem~\ref{asy}. Section~\ref{small} treats small $N$. It
contains exact non-existence certificates, which determine $t(N)$ for all $N\le32$ except $N=21,27,28,29,31$, and a discussion of $N=29$, where the largest
orders of states and of designs seem to differ. Six of the certificates are checked by a program only and not in Lean, see Section~\ref{lean}. Theorem~\ref{gen} is proved in Section~\ref{many}, which does not depend on the other sections.

\sect{Operators with polynomial symbols}\label{sym}

Let $S$ be the projective line of $\C^2$, that is, the sphere $S^2$, with its rotation
invariant probability measure $\sigma$. For $x=(\alpha,\beta)\in S$ with
$\abs\alpha^2+\abs\beta^2=1$ let
$\ket x=\sum_a\binom Na^{1/2}\alpha^{N-a}\beta^a\ket a$ be the coherent state. We use
the angles $\alpha=\cos\frac\theta2$, $\beta=e^{\ii\varphi}\sin\frac\theta2$. By irreducibility
$(N+1)\int\ket x\bra x\dd\sigma=1$.

Let $\Pi_n$ be the space of real functions on $S$ that are restrictions of polynomials of
degree at most $n$ on $\R^3$. It has dimension $(n+1)^2$, and
$\Pi_n\otimes\C$ is spanned by
$\bar\alpha^{n-i}\bar\beta^i\alpha^{n-j}\beta^j$, $0\le i,j\le n$.
Norms $\norm f_2$ and inner products refer to $\sigma$. For a bounded
function $f$ put
\[
 Y_f=(N+1)\int f(x)\ket x\bra x\dd\sigma(x).
\]
Then $Y_1=1$, $\norm{Y_f}\le\norm f_\infty$, $\tr Y_f=(N+1)\int f$, and $Y_f$ is Hermitian
for real $f$.

\begin{lemma}\label{basic}
Let $f\in\Pi_t$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] A unit vector $\psi$ is anticoherent to order $t$ if and only if
$\bra\psi Y_g\ket\psi=\int g\dd\sigma$ for all $g\in\Pi_t$.
\item[(b)] On $\{0,\dots,N\}$ the function $a\mapsto\bra aY_f\ket a$ is a polynomial of degree at most
$t$, and $a\mapsto\bra aY_f^2\ket a$ is a polynomial of degree at most $2t$.
\item[(c)] $\norm f_\infty\le(t+1)\norm f_2$.
\item[(d)] $0\le\norm f_2^2-\frac1{N+1}\tr Y_f^2\le\frac{t(t+1)}{N+2}\norm f_2^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a harmonic polynomial $f$ of degree $k\le N$ the operators $Y_f$ transform with spin $k$, and they
are not zero, by the formula for $c_k$ below. So for $f\in\Pi_t\otimes\C$ they span the operators
of tensor rank at most $t$, which are the polynomials of degree at most $t$ in $J_x,J_y,J_z$. By
polarization these are spanned by the powers $(\mathbf n\cdot\mathbf J)^k$, $k\le t$. If
$\psi$ has order $t$, then $\bra\psi(\mathbf n\cdot\mathbf J)^k\ket\psi$ equals its mean over
$\mathbf n$, which is $\tr(\mathbf n\cdot\mathbf J)^k/(N+1)$ by Schur's lemma. Hence
$\bra\psi Y_g\ket\psi=\tr Y_g/(N+1)=\int g$. The converse is clear. For (b) consider a word
of length $k$ in $J_z,J_+,J_-$. In its diagonal entries a closed path of levels crosses every edge equally
often in both directions, so the square roots pair up, and the entry is a polynomial of degree at most $k$ in
$a$. A path that leaves $\{0,\dots,N\}$ contains a zero factor. Part (c) is the Cauchy--Schwarz inequality for the
reproducing kernel of $\Pi_t$, whose squared norm is $\dim\Pi_t=(t+1)^2$. For (d) note that
$\frac1{N+1}\tr Y_f^2=(N+1)\iint\abs{\ip xy}^2f(x)f(y)$. The kernel
$(N+1)\abs{\ip xy}^2$ acts on harmonics of degree $k$ as the scalar
$c_k=\frac{N!\,(N+1)!}{(N-k)!\,(N+k+1)!}=\prod_{i=1}^k\bigl(1-\frac{2i}{N+1+i}\bigr)
\ge1-\frac{k(k+1)}{N+2}$.
\end{proof}

\sect{Positive quadrature on few levels}\label{quad}

\begin{lemma}\label{bern}
Let $p$ be a real polynomial of degree at most $D$. Then
\[
 \sum_{b=0}^{N-1}\sqrt{(b+1)(N-b)}\;\abs{p(b+1)-p(b)}\le2D\sum_{a=0}^N\abs{p(a)} .
\]
\end{lemma}
\begin{proof}
Let $A=\frac N2+J_z$, so that $p(A)\ket a=p(a)\ket a$, and
$P(\phi)=e^{-\ii\phi J_y}p(A)e^{\ii\phi J_y}=p\bigl(\frac N2+\cos\phi\,J_z+\sin\phi\,J_x\bigr)$.
The entries of $P(\phi)$ are trigonometric polynomials of degree at most $D$, and the entries of $P'(0)=-\ii[J_y,p(A)]$
at $(b+1,b)$ and $(b,b+1)$ are $\frac12\sqrt{(b+1)(N-b)}\,(p(b+1)-p(b))$. Let $b$ run over the
even numbers below $N$ and let $U=\sum_b\varepsilon_b(\ket b\bra{b+1}+\ket{b+1}\bra b)$ with signs
$\varepsilon_b$. The pairs $\{b,b+1\}$ are disjoint, so $\norm U\le1$. The real
trigonometric polynomial $F(\phi)=\tr UP(\phi)$ has degree at most $D$, and $\abs F$ is at most the trace norm
$\sum\abs{p(a)}$ of $P(\phi)$. By Bernstein's inequality $\abs{F'(0)}\le D\sum_a\abs{p(a)}$. With suitable signs
$F'(0)$ is the part of the left side with even $b$. The odd $b$ are treated in the same way.
\end{proof}

Let $\alpha$ be a map of $\{0,\dots,N\}$ to itself. We regard $\alpha(a)$ as the level to which $a$ is moved.
Let $c(b)$ be the number of $a$ such that the edge $(b,b+1)$ lies between $a$ and $\alpha(a)$.

\begin{lemma}\label{weights}
Suppose that $8t\,c(b)\le\sqrt{(b+1)(N-b)}$ for $0\le b<N$. Then there are weights $w_m\ge0$ on the
image of $\alpha$ with $w_m\le\frac2{N+1}\abs{\alpha^{-1}(m)}$ and
\[
 \sum_mw_m\,p(m)=\frac1{N+1}\sum_{a=0}^Np(a)\qquad\text{for all polynomials $p$ of degree at most }2t .
\]
\end{lemma}
\begin{proof}
Lemma~\ref{bern} with $D=2t$ gives
\[
 \sum_a\abs{p(a)-p(\alpha(a))}\le\sum_bc(b)\abs{p(b+1)-p(b)}\le\tfrac12\sum_a\abs{p(a)} .
\]
Put $A_m=\abs{\alpha^{-1}(m)}$. Then $\sum_mA_m\abs{p(m)}=\sum_a\abs{p(\alpha(a))}\ge\frac12\sum_a\abs{p(a)}$. So
the functional $\ell(p)=\sum_ap(a)-\sum_mA_mp(m)$ satisfies $\abs{\ell(p)}\le\sum_mA_m\abs{p(m)}$.
By the Hahn--Banach theorem $\ell(p)=\sum_m\delta_mp(m)$ with $\abs{\delta_m}\le A_m$. Take
$w_m=(A_m+\delta_m)/(N+1)$.
\end{proof}

\sect{Matrix elements away from the diagonal}\label{off}

\begin{lemma}\label{decay}
Let $f$ be a complex polynomial of degree at most $t$ on $S$ with $\abs f\le M$. For
$0\le a<b\le N$ and $q=b-a$,
\[
 \abs{\bra aY_f\ket b}\le M\Bigl(\frac{et}{q}\cdot\frac{\sqrt{b\,(N-a)}}{N}\Bigr)^{q} .
\]
\end{lemma}
\begin{proof}
Write $s=\sin\frac\theta2$, $c=\cos\frac\theta2$. Since $\ip ax\ip xb$ is $e^{-\ii q\varphi}$ times a function of $\theta$, only the
component $f_q(\theta,\varphi)=\frac1{2\pi}\int_0^{2\pi}f(\theta,\varphi+\tau)e^{-\ii q\tau}\dd\tau$
contributes. It satisfies $\abs{f_q}\le M$, it vanishes for $q>t$, and for $q\le t$ it has the form
$e^{\ii q\varphi}(sc)^qG(s^2)$ with a polynomial $G$ of degree at most $t-q$.

\emph{Claim:} $\abs G\le(et/q)^qM$ on $[0,1]$. Fix $u\in[0,1]$ and put $\tau=q/t$, $c_0=1-2u$,
$k=c_0/\cosh\tau$, $\kappa=\sqrt{1-k^2}$. For real $\psi$ let
\[
 A(\psi)=\tfrac12(\kappa\cos\psi-\ii\sin\psi),\qquad B(\psi)=\tfrac12(1-k\cos\psi)\in[0,1] .
\]
Then $\abs A^2=B(1-B)$. (The point with $s^2=B(\psi)$ runs along a great circle.) So
$F=A^qG(B)$ satisfies $\abs F\le M$ on the real line. It is a trigonometric polynomial of degree at most
$t$, and the maximum principle for $e^{\ii t\psi}F(\psi)$ in the upper half-plane gives
$\abs{F(\ii\tau)}\le e^{t\tau}M=e^qM$. Now $B(\ii\tau)=\frac12(1-k\cosh\tau)=u$, and
$A(\ii\tau)=\frac12(\kappa\cosh\tau+\sinh\tau)\ge\sinh\tau\ge\tau$, because
$\kappa^2\cosh^2\tau=\cosh^2\tau-c_0^2\ge\sinh^2\tau$. Hence $\tau^q\abs{G(u)}\le e^qM$.

With $\int c^{2(m-j)}s^{2j}\dd\sigma=\bigl((m+1)\binom mj\bigr)^{-1}$ for $m=N+q$, $j=b$ we obtain
\[
 \abs{\bra aY_f\ket b}\le\Bigl(\frac{et}q\Bigr)^qM\,\frac{N+1}{N+q+1}\,
 \frac{\binom Na^{1/2}\binom Nb^{1/2}}{\binom{N+q}b},
 \qquad
 \frac{\binom Na\binom Nb}{\binom{N+q}b^2}
 =\Bigl(\frac{N!}{(N+q)!}\Bigr)^2\frac{b!}{a!}\,\frac{(N-a)!}{(N-b)!}
 \le\frac{b^q(N-a)^q}{N^{2q}} .\qedhere
\]
\end{proof}

Put $\rho(a,a)=1$ and, for $a\ne b$ and $q=\abs{a-b}$,
\begin{equation}\label{rho}
 \rho(a,b)=\min\Bigl\{1,\Bigl(\frac{et}{q}\cdot\frac{\sqrt{\max(a,b)\,(N-\min(a,b))}}N\Bigr)^{q}\Bigr\} .
\end{equation}
Then $\abs{\bra aY_f\ket b}\le\norm f_\infty\,\rho(a,b)$ for all $a,b$ and $f\in\Pi_t$.

\sect{The levels}\label{levels}

Let $N\ge256\,t^2$. Put $K=\bigl\lfloor\sqrt{(N+1)/2}\bigr\rfloor-1$ and $M=N+1-2K^2$. Then
\begin{equation}\label{KM}
 K+1\ge11t,\qquad 4K+2\le M\le8K+7 .
\end{equation}
We cut $\{0,\dots,N\}$ into intervals, each with a centre.
\begin{itemize}\setlength{\itemsep}{1pt}
\item The \emph{outer} intervals are $s^2\le a\le s^2+2s$ with centre $s(s+1)$, for $0\le s<K$, and their images
under $a\mapsto N-a$.
\item The remaining $M$ levels $K^2\le a<K^2+M$ are cut at $K^2+\lfloor\frac M4\rfloor$,
$K^2+\lfloor\frac M2\rfloor$ and $K^2+M-\lfloor\frac M4\rfloor$ into four \emph{middle} intervals
$u\le a<v$ with centres $\lfloor\frac{u+v}2\rfloor$.
\end{itemize}
The middle intervals have between $K$ and $2K+3$ elements, the first and the last of them at most $2K+1$. Let
$\alpha(a)$ be the centre of the interval of $a$, and let $A(a)$ be the size of that interval.

\begin{lemma}\label{cross}
The map $\alpha$ satisfies the hypothesis of Lemma~\ref{weights}.
\end{lemma}
\begin{proof}
Let $b$ be in an outer interval $s^2\le b\le s^2+2s$. Then $c(b)\le s$, $b+1>s^2$ and
$N-b\ge K^2+M>(K+1)^2\ge64t^2$. The mirror images are the same. For $b$ in the middle
$c(b)\le K+1$ and $(b+1)(N-b)\ge K^2(K^2+M)\ge K^2(K^2+4K+2)$. This is at least
$\frac{64}{121}(K+1)^4\ge64t^2(K+1)^2$, since $K\ge10$.
\end{proof}

Let $w_m$ be the weights of Lemma~\ref{weights}. They live on the centres, and $w_m\le2A(m)/(N+1)$.

\begin{lemma}\label{inter}
$\displaystyle\sum_{m\ne m'}\sqrt{w_mw_{m'}}\sum_{c=0}^N\rho(m,c)\,\rho(c,m')\le\frac{19}{N+1}$, where $m,m'$ run over the centres.
\end{lemma}
\begin{proof}
Let $m$ be a centre, $c$ a level outside its interval, and $q=\abs{m-c}$.

\emph{Outer centres.} Let $m=s(s+1)$. Then $q\ge s+1$ and $\max(m,c)\le s^2+s+q\le q^2$. By \eqref{rho}
$\rho(m,c)\le(et/\sqrt N)^q\le(e/16)^q\le0.17^q$. Moreover $A(m)=2s+1\le2q-1$, and $A(c)\le2q+1$. Indeed, if $c$
lies in $[s'^2,s'^2+2s']$, then $s'^2\le q^2$. If $c$ is in a mirror image or in the first middle interval, then $q\ge K$ and $A(c)\le2K+1$.
In the other middle intervals $q\ge2K$ and $A(c)\le2K+3$. The mirror images are the same. So
\[
 \sqrt{A(m)}\,\rho(m,c)\le q\cdot0.17^q\le0.525\cdot3^{-q},\qquad
 \sqrt{A(c)A(m)}\,\rho(m,c)\le2q\cdot0.17^q\le1.05\cdot3^{-q} .
\]

\emph{Middle centres.} Now $q\ge K/2$, hence $q\ge5t$, and all sizes are at most $2K+3\le4q+3\le5q$. With
$u=\min(m,c)$ we have $(u+q)(N-u)\le N^2/4+qN$, so
$\rho(m,c)^{2/q}\le\frac{e^2t^2}{q^2}\bigl(\frac14+\frac qN\bigr)\le e^2\bigl(\frac1{100}+\frac1{1280}\bigr)<0.283^2$. Since
$4q+3\le q^2$,
\[
 \sqrt{A(m)}\,\rho(m,c)\le q\cdot0.283^q\le2.25\cdot3^{-q},\qquad
 \sqrt{A(c)A(m)}\,\rho(m,c)\le5q\cdot0.283^q\le11.25\cdot3^{-q} .
\]

\emph{Summation.} Put $S(c)=\sum_{m\ne\alpha(c)}\sqrt{A(m)}\,\rho(m,c)$. Centres on the same side of $c$ have different $q$, and
$q\ge5$ for middle centres. Therefore
$S(c)\le2\bigl(0.525\sum_{q\ge1}3^{-q}+2.25\sum_{q\ge5}3^{-q}\bigr)<0.56$. Next,
\[
 \sum_c\sqrt{A(c)}\,S(c)\le2\sum_{s\ge0}2\cdot1.05\sum_{q>s}3^{-q}+4\cdot2\cdot11.25\sum_{q\ge5}3^{-q}<3.71 .
\]
For fixed $c$ split off the centre $\alpha(c)$ and use $\rho\le1$ there. Since $\sqrt{A(c)}\ge1$,
\[
 \sum_{m\ne m'}\sqrt{w_mw_{m'}}\,\rho(m,c)\rho(c,m')\le\frac2{N+1}\bigl(2\sqrt{A(c)}\,S(c)+S(c)^2\bigr)
 \le\frac{2\cdot2.56}{N+1}\sqrt{A(c)}\,S(c) .
\]
Summation over $c$ gives at most $2\cdot2.56\cdot3.71/(N+1)<19/(N+1)$.
\end{proof}

\sect{Proof of Theorem \ref{exist}}\label{fix}

Let $\psi_0=\sum_m\sqrt{w_m}\,\ket m$, a unit vector.

\begin{lemma}\label{start}
Put $r=\frac1{2(t+1)}$. For $f,g\in\Pi_t$
\begin{align}
 \Bigl|\bra{\psi_0}Y_f\ket{\psi_0}-\int f\Bigr|&\le\tfrac25\,r\,\norm f_2,\label{e1}\\
 \bigl|\operatorname{Re}\langle Y_g\psi_0,Y_f\psi_0\rangle-(g,f)\bigr|&\le\tfrac25\,\norm g_2\norm f_2 .\label{e2}
\end{align}
\end{lemma}
\begin{proof}
By Lemma~\ref{basic}(b) and the quadrature the diagonal terms of $\bra{\psi_0}Y_f\ket{\psi_0}$ give
$\sum_mw_m\bra mY_f\ket m=\frac1{N+1}\tr Y_f=\int f$. Let $\Sigma$ be the sum in Lemma~\ref{inter}. The terms $c=m,m'$ show that
$2\rho(m,m')\le\sum_c\rho(m,c)\rho(c,m')$. So the other terms are at most $\frac12\Sigma\norm f_\infty$. By Lemma~\ref{basic}(c)
and $(t+1)^2\le4t^2\le N/64$ this is at most $\frac{19}{2(N+1)}(t+1)\norm f_2\le\frac{19}{128(t+1)}\norm f_2$, which implies \eqref{e1}.

In the same way the diagonal terms of $\norm{Y_f\psi_0}^2$ give $\sum_mw_m\bra mY_f^2\ket m=\frac1{N+1}\tr Y_f^2$, because this is the case of degree
$2t$ in Lemma~\ref{weights}. The others are at most $\Sigma\norm f_\infty^2\le\frac{19}{64}\norm f_2^2$. With Lemma~\ref{basic}(d)
we get $\bigl|\norm{Y_f\psi_0}^2-\norm f_2^2\bigr|\le\bigl(\frac1{128}+\frac{19}{64}\bigr)\norm f_2^2\le\frac25\norm f_2^2$.
Polarization of this quadratic form yields \eqref{e2}.
\end{proof}

For $g\in\Pi_t$ let $\psi_g=\psi_0+\frac12Y_g\psi_0$. Since $Y_g$ and $Y_f$ are Hermitian,
\begin{equation}\label{expand}
 \bra{\psi_g}Y_f\ket{\psi_g}=\bra{\psi_0}Y_f\ket{\psi_0}+\operatorname{Re}\langle Y_g\psi_0,Y_f\psi_0\rangle
 +\tfrac14\langle Y_g\psi_0,Y_fY_g\psi_0\rangle .
\end{equation}
Define $\Phi(g)\in\Pi_t$ by $(\Phi(g),f)=(g,f)-\bra{\psi_g}Y_f\ket{\psi_g}+\int f$ for all $f\in\Pi_t$. If $\Phi(g)=g$, then
$\bra{\psi_g}Y_f\ket{\psi_g}=\int f$ for all $f\in\Pi_t$. The choice $f=1$ gives $\norm{\psi_g}=1$, and
$\psi_g$ has order $t$ by Lemma~\ref{basic}(a). So it remains to see that $\Phi$ is a contraction of the ball $\norm g_2\le r$.

By \eqref{e2} $\norm{Y_g\psi_0}^2\le\frac75\norm g_2^2$. By Lemma~\ref{basic}(c) $\norm{Y_f}\le(t+1)\norm f_2=\norm f_2/(2r)$.
For $\norm g_2\le r$ the identity \eqref{expand} therefore gives
\[
 \norm{\Phi(g)}_2\le\tfrac25r+\tfrac25r+\tfrac14\cdot\tfrac1{2r}\cdot\tfrac75r^2=\tfrac{39}{40}\,r .
\]
For $\norm g_2,\norm{g'}_2\le r$ and $h=g-g'$ the difference of the quadratic terms is
$\frac14\bigl(\langle Y_h\psi_0,Y_fY_g\psi_0\rangle+\langle Y_{g'}\psi_0,Y_fY_h\psi_0\rangle\bigr)$, so
\[
 \norm{\Phi(g)-\Phi(g')}_2\le\Bigl(\tfrac25+\tfrac14\cdot2\cdot\tfrac1{2r}\cdot\tfrac75r\Bigr)\norm h_2=\tfrac34\norm h_2 .
\]
By the contraction principle $\Phi$ has a fixed point. This proves Theorem~\ref{exist}.\qed

\begin{remark}
The iteration $g\mapsto\Phi(g)$ from $g=0$ is an algorithm. In practice it converges for much smaller $N$. For the following table the
levels are the integers nearest to $N\sin^2(\pi j/2n)$, $0\le j\le n$, for a suitable $n$ close to $2t$, and the weights solve the
quadrature equations of degree $2t$. The error is the norm of the multipoles of ranks $1,\dots,t$.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}\toprule
$t$ & $N$ & $N/t^2$ & levels & error of $\psi_0$ & steps to $10^{-14}$\\\midrule
$20$ & $2000$ & $5$ & $43$ & $4\cdot10^{-9}$ & $1$\\
$20$ & $1600$ & $4$ & $43$ & $1\cdot10^{-6}$ & $3$\\
$20$ & $1200$ & $3$ & $42$ & $3\cdot10^{-3}$ & $10$\\
$20$ & $1000$ & $2.5$ & $46$ & $5\cdot10^{-3}$ & $26$\\
$12$ & $360$ & $2.5$ & $34$ & $2\cdot10^{-2}$ & $23$\\\bottomrule
\end{tabular}
\end{center}
So the constant $256$ is not close to optimal, and already the explicit superposition $\psi_0$ of about $2t$ levels is anticoherent to high accuracy for
$N\ge4t^2$. We have not tried to lower the constant.
\end{remark}

\sect{The necessary condition}\label{grid}

\subsection*{A missing outcome}
Let $\psi$ be a unit vector of order $t$ and write $P_a=\abs{\ip a\psi}^2$ in a rotated basis, which we are free to choose. As in the
proof of Lemma~\ref{basic},
\begin{equation}\label{unif}
 \sum_{a=0}^NP_a\,g(a)=\frac1{N+1}\sum_{a=0}^Ng(a)\quad\text{for all polynomials }g\text{ of degree at most }t .
\end{equation}
There is a basis with $P_0=0$. Indeed, identify $\psi$ with the binary form
\begin{equation}\label{form}
 F(X,Y)=\sum_{a=0}^N\frac{\psi_aX^aY^{N-a}}{\sqrt{a!\,(N-a)!}} .
\end{equation}
Rotations act by unitary substitutions. The constant coefficient of $F(X,1)$ after the substitution
$(X,Y)\mapsto(\alpha X+\beta Y,-\bar\beta X+\bar\alpha Y)$ is $F(\beta,\bar\alpha)$, and a form of positive degree has a projective zero.
For $N=1$ the mean of $a$ would now be both $1$ and $\frac12$. Hence $N\ge2$. Moments on the uniform grid with a missing outcome were used for fixed low orders by
He \cite{he}. The following argument treats all orders.

Choose the parameters in the table, so that $2m-1+\deg w=t$.
\begin{center}
\begin{tabular}{@{}ccccc@{}}\toprule
$t$ & $c$ & $M$ & $m$ & $w(x)$\\\midrule
$2s+1$ & $1$ & $N$ & $s+1$ & $1$\\
$2s$ & $2$ & $N-1$ & $s$ & $N-x$\\\bottomrule
\end{tabular}
\end{center}
On $0,\dots,M$ consider the difference operator
\[
 T_cf(x)=(x+1)(M-x)[f(x)-f(x+1)]+x(M+c-x)[f(x)-f(x-1)] .
\]
Since $w(a)(a+1)(M-a)=w(a+1)(a+1)(M+c-a-1)$, it is self-adjoint for the weighted sum $\sum_{a=0}^Mw(a)f(a)g(a)$. With $\fall xk=x(x-1)\cdots(x-k+1)$,
\[
 T_c\fall xk=k(k+c)\fall xk-k^2(M-k+1)\fall x{k-1}\qquad(k\ge1),\qquad T_c1=0 .
\]
The diagonal entries are distinct. So for $1\le d\le M$ there is an eigenpolynomial $p$ of degree $d$ with eigenvalue $d(d+c)$, a Hahn polynomial, and it is
orthogonal to all polynomials of lower degree. If $p(0)=0$, the equation at $0$ gives $p(1)=0$ and then $p=0$ on the whole grid, which is impossible. We normalize
\begin{equation}\label{edge}
 p(0)=1,\qquad p(1)=1-\frac{d(d+c)}M .
\end{equation}

\subsection*{The bound}
Suppose $M<m(m+c)$ and take $d=\min(m,M)$. Then $d(d+c)>M$, and by \eqref{edge} $p$ has a root $\xi\in(0,1)$. Put $q=p/(x-\xi)$.
Orthogonality gives $\sum_{a=0}^Nw(a)p(a)q(a)=0$, where the extra endpoint for $M=N-1$ has weight zero. Use \eqref{unif} for $wpq$, which has degree
at most $t$, and $P_0=0$:
\begin{equation}\label{gap}
 0=\sum_{a=1}^NP_a\,w(a)\,(a-\xi)\,q(a)^2 .
\end{equation}
All terms are nonnegative, so $\sum P_aw(a)q(a)^2=0$. This contradicts \eqref{unif} for $wq^2$, whose uniform mean is positive, because $q\ne0$ has degree
$d-1<M$ and $w>0$ on $0,\dots,M$ except possibly at the excluded endpoint. Hence $M\ge m(m+c)$, which is $N\ge D(t)$.

\subsection*{Equality}
Let $M=m(m+c)$ and $d=m$. Now $p(1)=0$, and \eqref{gap} with $\xi=1$ shows that the support of $P$ consists of roots of $p$ and possibly of $N$ if $c=2$. So $p$
has no real non-integral root $\eta$. Otherwise $w(x)[p(x)/(x-\eta)]^2$ would have a positive uniform mean and vanish on the support.

We show that $p$ has such a root except in a few cases. Put $h_y=y!\,\fall My\,p(y)$. Then $h_0=1$, $h_1=0$ and for $1\le y<M$
\[
 h_{y+1}=\bigl[(y+1)(M-y)+y(M+c-y)-M\bigr]h_y-y^2(M+c-y)(M-y+1)h_{y-1} .
\]
Let $c=1$, $M\ge20$, or $c=2$, $M\ge15$. Then $h_6<0<h_8$: if the recurrence is started with $M=20+u$ or $M=15+u$, all coefficients of $-h_6$ and $h_8$ in $u$ are positive. A zero
exactly at $7$ is excluded by the factorizations
\begin{align*}
 c=1:\ &h_7=-12M^2(M-6)(M-2)(17M^3-1474M^2+11160M-21600),\\
 c=2:\ &h_7=-6M(M-3)(M+1)(34M^4-3033M^3+31493M^2-105480M+100800) .
\end{align*}
The last factors have no roots modulo $13$ and modulo $17$, respectively. So there is a root in $(6,7)$ or in $(7,8)$. For $c=2$, $M=8$ the recurrence gives
$p(5)=-\frac37$ and $p(6)=\frac5{14}$. The remaining pairs $(c,m)$ are $(1,1),(2,1),(1,2),(1,3)$, that is, $t=1,2,3,5$.

In these cases the monic multiples of $p$ are $x-1$ for $t=1,2$, $(x-1)(x-5)$ for $t=3$ and $(x-1)(x-6)(x-11)$ for $t=5$. Equation \eqref{unif} determines
the probabilities, since the Vandermonde matrix of the possible levels is invertible.
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}cccll@{}}\toprule
$t$ & $N$ & Support & Ratios of $P_a$ & Form $F$ up to scale and rotation\\\midrule
$1$ & $2$ & $1$ & $1$ & $XY$\\
$2$ & $4$ & $1,4$ & $2:1$ & $2\sqrt2\,XY^3+X^4$\\
$3$ & $6$ & $1,5$ & $1:1$ & $XY^5-X^5Y$\\
$5$ & $12$ & $1,6,11$ & $7:11:7$ & $XY^{11}+11X^6Y^6-X^{11}Y$\\\bottomrule
\end{tabular}
\end{center}
A phase and a rotation about the $z$-axis fix the phases at two levels. For $t=5$ the fifth moment vanishes by reversal of the direction, hence also for complex directions, and
$\langle J_+^5\rangle=0$. The transitions $1\to6$ and $6\to11$ have the same ladder factor, so $\bar\psi_6\psi_1+\bar\psi_{11}\psi_6=0$. With $\psi_1,\psi_6>0$ this gives
$\psi_{11}=-\psi_1$.

Conversely, the listed vectors have the stated order. The diagonal part of the expectation of a word of length $k\le t$ is the normalized trace, by Lemma~\ref{basic}(b) and the equations for
$P$. The gaps between occupied levels exceed $t$ except for $t=5$, where the remaining terms are multiples of $\langle J_\pm^5\rangle=0$. This proves Theorem~\ref{nec}.\qed

The roots of the four forms are the vertices of the regular polyhedra named in Section~1. For $t=5$ the ten roots other than $0,\infty$ satisfy $(X/Y)^5=(11\pm5\sqrt5)/2$.

\begin{remark}
A second proof of the bound counts dimensions. Let $p=\lfloor\frac{t-1}2\rfloor$, $p+q=t$. In the model of binary forms the operators $x^\mu\partial^\nu$ with $\abs\mu=p$,
$\abs\nu=q$ span a space of dimension $(p+1)(q+1)$ of maps $\V_N\to\V_{N+p-q}$. If $Y,Y'$ belong to it, then $Y^\dagger Y'$ is a polynomial of degree at most $t$ in $\mathbf J$. So
$\langle Y\psi,Y'\psi\rangle=\tr(Y^\dagger Y')/(N+1)$, the map $Y\mapsto Y\psi$ is injective, and $(p+1)(q+1)\le N+p-q+1$, which is $N\ge D(t)$.
\end{remark}

\sect{An asymptotic improvement}\label{lev}

Put $M=N+1$ and $d_r=2r+1$. Let $E_{r,m}$, $\abs m\le r$, be orthonormal tensor operators of rank $r$ on $\V_N$ and $W_r$ their span. For a unit vector $\psi$ let
$A_r=\sum_m\abs{\bra\psi E_{r,m}\ket\psi}^2$, so $A_0=1/M$. The map $X\mapsto\sum_mE_{r,m}^\dagger XE_{r,m}$ acts on $W_a$ as the scalar $(d_r/M)R_r(a)$, where the
$R_r$ are Racah polynomials in $y=a(a+1)$ \cite{kt,te}. They satisfy $R_0=1$, $R_r(0)=1$, $R_r(a)=R_a(r)$,
\begin{equation}\label{rec}
 yR_r=\alpha_r(R_r-R_{r+1})+\gamma_r(R_r-R_{r-1}),\quad
 \alpha_r=\frac{(r+1)(M^2-(r+1)^2)}{2(2r+1)},\ \ \gamma_r=\frac{r(M^2-r^2)}{2(2r+1)},
\end{equation}
and $\sum_ad_aR_r(a)R_s(a)=\delta_{rs}M^2/d_r$. Applied to $\ket\psi\bra\psi$ the map yields
\begin{equation}\label{mw}
 A_r=\frac{d_r}M\sum_{a=0}^NR_r(a)A_a .
\end{equation}
If $\psi$ has order $t$, then $A_1=\dots=A_t=0$.

\begin{lemma}\label{lp}
Let $\phi:\{0,\dots,N\}\to\R$ and $f(a)=\sum_rd_r\phi_rR_r(a)$. If $\phi_r\le0$ for $r>t$ and $f\ge0$ on $\{t+1,\dots,N\}$, and if a state of order $t$ exists, then
$f(0)\le M\phi_0$.
\end{lemma}
\begin{proof}
By \eqref{mw}, $f(0)A_0\le\sum_af(a)A_a=M\sum_r\phi_rA_r\le M\phi_0A_0$.
\end{proof}

Let $h_k=\sum_{r\le k}d_rR_r$, a polynomial of degree $k$ in $y$ with $h_k(0)=(k+1)^2$. It is the reproducing kernel at $y=0$ for polynomials of degree at most $k$. So the $h_k$
are orthogonal for the weights $a(a+1)d_a$, $1\le a\le N$, and for $1\le k<N$ all zeros of $h_k$ are simple and positive. Let $y_k$ be the smallest one. It decreases in $k$.

\begin{theorem}\label{finite}
Let $1\le k<N$ and $(k+1)^2<N+1$. If a pure state of spin $N/2$ has order $t$, then $(t+1)(t+2)<y_k$.
\end{theorem}
\begin{proof}
Put $d=t+1$ and suppose $d(d+1)\ge y_k$. Let $T(y)=h_k(y)/(y_k-y)$ and $\phi_r=h_k(r)T(r)=h_k(r)^2/(y_k-r(r+1))$, with $\phi_r=0$ if $y_k=r(r+1)$. Then $\phi_r\le0$ for $r\ge d$.

We show that $f\ge0$ everywhere. By the Christoffel--Darboux formula $T$ is a positive multiple of $\sum_{i<k}h_i(y)h_i(y_k)/\nu_i$ with $\nu_i>0$, and $h_i(y_k)>0$ since $y_i>y_k$. So
$T$ and $h_k$ are combinations of the $R_r$ with nonnegative coefficients. Products $R_aR_b$ are again such combinations. Indeed, the composition of the two maps $X\mapsto\sum E^\dagger XE$
for the ranks $a$ and $b$ is completely positive and commutes with rotations, so by Schur's lemma it is a combination of these maps with nonnegative coefficients. Hence $\phi_r=\sum_ce_cR_c(r)$ with $e_c\ge0$, and
$f(a)=e_aM^2/d_a\ge0$ by orthogonality.

Finally $\phi_0=(k+1)^4/y_k$, and since $h_k$ reproduces the value at $0$ and $\deg T=k-1$,
$f(0)=\sum_rd_rh_k(r)T(r)=M^2T(0)=M^2(k+1)^2/y_k$. Lemma~\ref{lp} gives $M\le(k+1)^2$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem \ref{asy}]
For every $L$ one has $R_r(a)-J_0(2ra/N)\to0$ uniformly for $r,a\le L\sqrt N$ as $N\to\infty$ \cite[Lemma III.2]{barg}. Let $k+1=\lceil\sqrt{N+1}\,\rceil-1$. Then
$h_k(a)/(k+1)^2\to2J_1(u)/u$ with $u=2ka/N$, uniformly on compact sets, hence $\sqrt{y_k}\sim\jj N/(2k)\sim\frac{\jj}2\sqrt N$. By Theorem~\ref{finite} $t+1<\sqrt{y_k}$.
\end{proof}

\begin{remark}
In the limit this is the linear program of Cohn and Elkies \cite{ce} for circle packings, and $\phi$ is a discrete form of Levenshtein's function \cite{le}. A packing density bound $\Delta$ corresponds to
$N\ge(\frac1{4\Delta}-o(1))\,t^2$. The hexagonal lattice is feasible for the limiting program, so this method cannot give a constant above $\sqrt3/(2\pi)=0.2757$.
\end{remark}

\sect{Small spins}\label{small}

\subsection*{A linear program with complementary projections}
Let $\rho=\ket\psi\bra\psi$ for a unit vector $\psi$ of order $t$, let $\rho_L$ be its component of rank $L$ and $a_L=\norm{\rho_L}^2$ in the Hilbert--Schmidt norm. So $a_L=0$ for $1\le L\le t$.
Let $p+q=t$ and $M=N+p-q\ge0$. By the remark at the end of Section~\ref{grid} the maps $Y:\V_N\to\V_M$ spanned by $x^\mu\partial^\nu$, $\abs\mu=p$, $\abs\nu=q$, satisfy
$\langle Y\psi,Y'\psi\rangle=\tr(Y^\dagger Y')/(N+1)$. If $Y_i$ is an orthonormal basis of this space, the vectors $\sqrt{N+1}\,Y_i\psi$ are orthonormal. Therefore
\[
 B^{p,q}=1-(N+1)\sum_iY_i\,\rho\,Y_i^\dagger
\]
is an orthogonal projection in $\V_M$ of rank $M+1-(p+1)(q+1)$. The idea to use such a complement goes back to He \cite{he}. The map $\rho\mapsto B^{p,q}$ commutes with rotations. For unit tensor
operators $T^{(N)}_{L,m}$ with the standard phases it sends $T^{(N)}_{L,m}$ with $L\ge1$ to $\beta_LT^{(M)}_{L,m}$, where
\[
 \beta_L=-(N+1)\sum_{s}(2s+1)(-1)^{\frac{N+M}2+s+L}
 \begin{Bmatrix}\frac N2&\frac N2&L\\[1pt]\frac M2&\frac M2&s\end{Bmatrix},\qquad s=\tfrac{\abs{p-q}}2,\dots,\tfrac{p+q}2 .
\]
Let $A\in\{\rho,B^{p,q}\}$ act on $\V_{M_1}$ and $A'\in\{\rho,B^{p',q'}\}$ on $\V_{M_2}$, with factors $\beta_L,\beta'_L$, where $\beta_L=1$ for $\rho$. For the projection $P_J$ onto spin $J$ in $\V_{M_1}\otimes\V_{M_2}$,
\begin{equation}\label{ineq}
 0\le\frac{\tr(A\otimes A')P_J}{2J+1}=\frac{\tr A\,\tr A'}{(M_1+1)(M_2+1)}+
 \sum_{L=t+1}^N(-1)^{\frac{M_1+M_2}2+J}
 \begin{Bmatrix}\frac{M_1}2&\frac{M_1}2&L\\[1pt]\frac{M_2}2&\frac{M_2}2&J\end{Bmatrix}\beta_L\beta'_L\,a_L .
\end{equation}
Replacing $A'$ by its time reversal multiplies the term with $L$ by $(-1)^L$. For $A=A'=\rho$ the expression \eqref{ineq} vanishes if $N-J$ is odd, because $\psi\otimes\psi$ is symmetric. All square roots occur in pairs, so
the coefficients of the $a_L$ are rational. Thus a state of order $t$ gives a feasible point $a_L\ge0$ of a linear program with rational data, and a nonnegative combination of the constraints that is negative for all $a_L\ge0$ is a proof that no state exists.

\subsection*{More copies}
Let $\tilde\psi$ be the time reversal of $\psi$ and write $[\,\cdot\,]_J$ for the projection of a tensor product onto total spin $J$. Up to a factor, $[\psi\tilde\psi]_L$
is $\rho_L$, so it vanishes for $1\le L\le t$. For $A=N,N-2,\dots$ put $x_{A,J}=[[\psi\psi]_A\psi]_J$ and $y_{A,K}=[[\psi\psi]_A\tilde\psi]_K$. The Gram matrices
\[
 X_J=\Bigl(\frac{\ip{x_{A,J}}{x_{B,J}}}{2J+1}\Bigr)_{A,B},\qquad Y_K=\Bigl(\frac{\ip{y_{A,K}}{y_{B,K}}}{2K+1}\Bigr)_{A,B}
\]
are positive semidefinite, and recoupling gives with one common sign
\begin{equation}\label{three}
 (Y_K)_{AB}=\pm\sum_J(2J+1)\begin{Bmatrix}A&\frac N2&K\\[1pt]B&\frac N2&J\end{Bmatrix}(X_J)_{AB} .
\end{equation}
The exchange of the last two factors acts on the index $A$ by a symmetric matrix $T_J$ of $6j$ symbols with $T_J\le1$, and $T_JX_J=X_J$. Order $t$ implies $r^{\mathsf T}Y_K=0$ for the vectors
$r=r_{K,L}$, $1\le L\le t$, that recouple $y_{A,K}$ to $[\psi[\psi\tilde\psi]_L]_K$. Suppose that there are matrices $B_K=G_KG_K^{\mathsf T}+\sum_L(r_{K,L}v_{K,L}^{\mathsf T}+v_{K,L}r_{K,L}^{\mathsf T})$ and a number $\lambda$ such that
\[
 \lambda(1-T_J)-D_J>0\quad\text{for all }J,\qquad (D_J)_{AB}=\pm(2J+1)\sum_K\begin{Bmatrix}A&\frac N2&K\\[1pt]B&\frac N2&J\end{Bmatrix}(B_K)_{AB} .
\]
Then there is no state of order $t$. For $\sum_J\tr D_JX_J=\sum_K\tr B_KY_K\ge0$, while the trace of the first matrix with $X_J$ gives $-\sum_J\tr D_JX_J>0$. With four copies there are two identities like \eqref{three}, with one and
with two factors $\tilde\psi$, and two exchanges.

\begin{prop}\label{excl}
There is no pure state of order $t$ in spin $N/2$ for the following pairs $(N,t)$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] Two copies: $(5,2),(7,3),(10,4),(11,4),(14,5),(18,6),(27,8),(28,8)$.
\item[(b)] Three copies: $(13,4),(17,5),(20,6),(21,6),(26,7),(29,8),(30,8),(31,8),(32,8),(36,9)$.
\item[(c)] Four copies: $(9,3),(15,4),(19,5),(22,6),(23,6),(25,6)$.
\end{enumerate}
\end{prop}
\begin{proof}
The certificates are stored in the folder \code{anc/exact}. They were found in floating-point arithmetic, rounded, and are checked by scripts that use only integers and fractions. In (a) a certificate is a rational combination of at most $24$ of the
constraints \eqref{ineq}. In (b) the matrices $G_K,v_{K,L}$ are rational. Each $6j$ symbol is a rational number times square roots that depend on one triple of spins, and after scaling rows and
columns all matrices are rational. Positive definiteness is decided by elimination. In (c) the $6j$ symbols are approximated from their exact squares with an error below $2^{-160}$, an upper bound for all later errors is carried along, and positive definiteness follows from
a dyadic approximate Cholesky factor and diagonal dominance. The scripts also check some further pairs, which follow from the ones listed or from Theorem~\ref{nec}.
Parts (a) and (b) are also proved in Lean. Part (c) is not formalized. It rests on the check by the script \code{four\_copies.py}.
\end{proof}

For example, for $(N,t)=(5,2)$ the constraints for $\rho\otimes\rho$ with $J=0,2,4$, which are equalities, and $B^{0,2}\otimes B^{0,2}$ with $J=0$ suffice. The exclusion of $(10,4)$ and $(11,4)$, hence the
threshold $j=6$ for order four, was observed numerically in \cite{bm} and announced by He \cite{he}. Certificates for these two pairs are also contained in \cite{own}.

A state of order $t$ also has all smaller orders. So Theorem~\ref{nec}, Proposition~\ref{excl} and the states of Proposition~\ref{new} determine $t(N)$ for all $N\le32$ except $N=21,27,28,29,31$. For $N=9,15,19,22,23,25$ this uses part (c) of Proposition~\ref{excl}.

\begin{table}[h]\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l*{16}{r}@{}}\toprule
$N$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9^*$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15^*$ & $16$\\
$t(N)$ & 0 & 1 & 1 & 2 & 1 & 3 & 2 & 3 & 2 & 3 & 3 & 5 & 3 & 4 & 3 & 5\\\midrule
$N$ & $17$ & $18$ & $19^*$ & $20$ & $21$ & $22^*$ & $23^*$ & $24$ & $25^*$ & $26$ & $27$ & $28$ & $29$ & $30$ & $31$ & $32$\\
$t(N)$ & 4 & 5 & 4 & 5 & 4--5 & 5 & 5 & 7 & 5 & 6 & 5--7 & 6--7 & 5--7 & 7 & 6--7 & 7\\\bottomrule
\end{tabular}
\caption{Values of $t(N)$. In five cases only a range is known. An asterisk means that the upper bound is Proposition~\ref{excl}(c). It is checked by a program in exact integer arithmetic, and only the lower bound is proved in Lean.}\label{tab}
\end{table}

\subsection*{Comparison with designs and the case $N=29$}
Bj\"ork et al.\ \cite[Section 7]{stars} conjectured that for each $N$ the largest order of a pure state equals the largest strength of a spherical design with $N$ points. Searches for both objects for $4\le N\le60$ gave equal numbers for all $N$ except
$N=29$.

\begin{prop}\label{new}
\textup{(a)} For $2\le N\le32$ there are pure states of the orders listed in Table~\ref{tab}, where the first number is meant if there are two.

\noindent\textup{(b)} Pure states of spin $N/2$ of order $t$ exist for
\[
 (N,t)=(37,7),(43,7),(45,8),(47,8),(49,8),(51,8),(52,9),(53,8),(55,9),(57,9),(58,9),(59,9).
\]
\end{prop}
\begin{proof}
For $N=2,4,6,12$ see Theorem~\ref{nec}. The script \code{explicit.py} in the folder \code{anc/exact} checks explicit states for $N=3,5,7,8,10,11,16,24,30$ in exact arithmetic with square roots. For example, for $N=8$ take
probabilities $(5,14,5)/24$ on the levels $0,4,8$. For $N=24$ take the form $f^4+y\,h^3$ with the octahedral forms $f=XY(X^4-Y^4)$ and $h=X^8+14X^4Y^4+Y^8$. Here $\operatorname{Re}y=415/148032$ and
$\abs y^2=145/4144896$. By symmetry only the multipoles of ranks $4$ and $6$ have to vanish, and this fixes the two numbers. The state for $N=16$ is from \cite{gr}.

In all other cases put $\psi_a=\binom Na^{1/2}\varphi_a$. The conditions become $t(t+2)$ real quadratic equations with rational coefficients, namely
$\sum_a\binom{N-q}a\overline{\varphi_a}\varphi_{a+q}\,p(a)=0$ for $0\le q\le t$ and polynomials $p$ of degree at most $t-q$, with mean zero if $q=0$. For $N=14,18,32$ we use a symmetric ansatz, which reduces the number of
equations and unknowns. At a stored approximate zero a floating-point right inverse of the derivative, read
as an exact dyadic matrix, satisfies the hypotheses of a contraction argument. All inequalities are checked in exact rational arithmetic by
the script \code{states.py}.
\end{proof}

States of these orders for $N\le32$ were known numerically and are listed in \cite{gr}. The pairs in (b) are the sizes at most $59$ for which that table gives no state, apart from $N=29$. In each case the order equals the strength listed there for designs.

Spherical $6$-designs with $29$ points are known. Hardin and Sloane \cite{hs} gave evidence, mostly numerical, for $6$-designs with $24$, $26$ and every number $M\ge28$ of points. Li \cite{li} proved with computer-assisted
certificates in Lean that there are $6$-designs on $S^2$ with $26$ points and with every number $M\ge28$ of points. We checked the case $M=29$ again, with the script \code{design.py} and with a Lean proof that uses only the kernel.

For $N=29$ and $t=6$ there are $55$ parameters up to rotation and $48$ equations. More than $15000$ random starts for a state always stopped at a positive value. The smallest norm of the multipoles of ranks
$1$ to $6$ was $1.340\cdot10^{-3}$, found repeatedly and attained by a state with a twofold axis. Searches in all subspaces with cyclic or dihedral symmetry gave nothing smaller. This suggests that $t(29)=5$. Since there are $6$-designs
with $29$ points \cite{li}, the conjecture would then fail for $N=29$. But this is not a proof. We tried to find one. The linear program and the relaxation with three copies are feasible for $(29,6)$. Four copies exclude neither $(21,5)$ nor $(27,6)$ according to floating-point computations,
and the smallest residual for $(21,5)$ is eight times larger than the one for $(29,6)$. A certificate for $N=29$ along these lines would need at least five copies, which is beyond our means.

\sect{Subspaces and more levels}\label{many}

In this section $q\ge2$ is fixed and $d=q-1$. The letter $C$ denotes constants that depend only on $q$ and may change from line to line. Let $S$ be the unit sphere of $\C^q$ with its invariant probability measure
$\dd z$, and let $\ket{z}_n=z^{\otimes n}\in H_n$ for $z\in S$. By irreducibility $D_n\int\ket z_n\bra z_n\dd z=1$.
Let $\mathcal P_m$ be the span of the functions $z^\mu\bar z^\nu$ on $S$ with $\abs\mu=\abs\nu=m$. These are the functions $z\mapsto\bra z_mA\ket z_m$ with $A\in\operatorname{End}H_m$. So
$\dim\mathcal P_m=D_m^2$, and $\mathcal P_m\subset\mathcal P_{m+1}$, $\mathcal P_m\mathcal P_n\subset\mathcal P_{m+n}$ because $\abs z=1$. Under $\mathrm U(q)$ both $\mathcal P_m$ and $\operatorname{End}H_m$ are the sum of pairwise
inequivalent irreducible representations $W_0,\dots,W_m$, where $W_L$ has highest weight $(L,0,\dots,0,-L)$.

For a bounded function $f$ put $Y_f=D_N\int f(z)\ket z_N\bra z_N\dd z$ on $H_N$. Then $\tr Y_f=D_N\int f$. For $N\ge t$ the operators $Y_f$ with $f\in\mathcal P_t$ are exactly the
$t$-body operators. Indeed $f\mapsto Y_f$ and the map from $\operatorname{End}H_t$ to the $t$-body operators are equivariant. The first is injective on $\mathcal P_t$ since the functions $\bra z_NT\ket z_N$ fill $\mathcal P_N\supset\mathcal P_t$. The second is
injective since its adjoint, the partial trace, maps $\ket z_N\bra z_N$ to $\ket z_t\bra z_t$ and is onto. So both images are the sum of the components $W_0,\dots,W_t$ of $\operatorname{End}H_N$. It follows that a linear map
$V:\C^K\to H_N$ is an isometry onto a subspace that is anticoherent to order $t$ if and only if
\begin{equation}\label{goal}
 V^\dagger Y_fV=\int f\,\dd z\cdot1\qquad\text{for all }f\in\mathcal P_t .
\end{equation}

\begin{proof}[Proof of Theorem \ref{gen}(a)]
This is the usual rank count for pure codes, see \cite{barg} for $q=2$.
Let $m=\lfloor t/2\rfloor$ and let $\Pi$ have rank $K$. If $Y$ and $Y'$ are $m$-body operators, $Y^\dagger Y'$ is a $2m$-body operator. By \eqref{pure}
$\langle Yv,Y'v'\rangle=D_N^{-1}\tr(Y^\dagger Y')\ip v{v'}$ for $v,v'$ in the subspace. Hence $Y\otimes v\mapsto Yv$ is injective and $D_m^2K\le D_N$. Moreover $D_N\le(N+1)^d$ and $D_m\ge(t/2)^d/d!$.
\end{proof}

\subsection*{Kernels}
Let $\beta_n(z,w)=D_n\abs{\ip zw}^{2n}$, so that $\int\beta_n(z,w)\dd w=1$. The operator with kernel $\beta_n$ maps $\mathcal P_m$ to itself. On $W_L$ it is the scalar $\prod_{i=0}^{L-1}\frac{n-i}{n+d+1+i}\ge1-\frac{L(L+d)}{n}$, as one sees from the
function $z_1^L\bar z_2^L$. Therefore, for $f\in\mathcal P_m\otimes E$ with a finite-dimensional Hilbert space $E$ and for $n\ge1$,
\begin{equation}\label{smooth}
 \iint\beta_n(z,w)\abs{f(z)-f(w)}^2\dd z\dd w\le\frac{2m(m+d)}n\,\norm f_2^2 .
\end{equation}
Let $R_m$ be the reproducing kernel of $\mathcal P_m$ in $L^2(S)$. It is real, symmetric and invariant, so $R_m(x,x)=D_m^2$. For $x\in S$ put
\[
 a_x=R_m(x,\cdot)/D_m,\qquad b_x=R_{2m}(x,\cdot)/D_m,\qquad k_x=a_xb_x .
\]
Then $\norm{a_x}_2=1$ and $\norm{b_x}_2=D_{2m}/D_m\le2^d$. For $F\in\mathcal P_m\otimes E$ we have $F(\cdot)R_m(\cdot,y)\in\mathcal P_{2m}\otimes E$, and hence
\begin{equation}\label{repro}
 F(y)=\int F(x)k_x(y)\dd x .
\end{equation}

\subsection*{Uniform maps}
For a linear map $V:\C^K\to H_N$ let $\Phi(z)=D_N^{1/2}\bra z_NV$, a row vector of length $K$. For a bounded function $F$ with values in the matrices $M_K$ put
\[
 \mu_V(F)=\int\Phi(z)F(z)\Phi(z)^\dagger\dd z,\qquad\text{so that }\ \mu_V(f\,u'u^\dagger)=\bra{Vu}Y_f\ket{Vu'}\quad(u,u'\in\C^K).
\]
We write $\norm\cdot$ for the operator norm and $\norm\cdot_1$ for the trace norm on $M_K$, and $\norm F_\infty=\sup\norm{F(z)}$. We say that $V$ is $\varepsilon$-uniform to order $m$ if
\[
 \Bigl|\mu_V(F)-\int\tr F\dd z\Bigr|\le\varepsilon\int\norm{F(z)}_1\dd z\qquad\text{for all }F\in\mathcal P_m\otimes M_K .
\]
So \eqref{goal} means that $V$ is $0$-uniform to order $t$. For $\xi:S\to\C^K$ bounded let $V[\xi]=D_N^{1/2}\int\Phi(z)\xi(z)\ket z_N\dd z$. For a constant function $\xi=u$ this is $Vu$.

\begin{lemma}\label{product}
Let $N\ge2$, $0<\varepsilon\le1$ and let $V$ be $\varepsilon$-uniform to order $10t$. Define $k_x$ with $m=t$. For $x\in S$ and $\xi,\xi'\in\mathcal P_{3t}\otimes\C^K$
\[
 \Bigl|\bra{V[\xi]}Y_{k_x}\ket{V[\xi']}-\int k_x\,\xi^\dagger\xi'\dd z\Bigr|\le C\Bigl(\varepsilon+\frac t{\sqrt N}+\frac{t^2}N\Bigr)\norm\xi_\infty\norm{\xi'}_\infty .
\]
\end{lemma}
\begin{proof}
Let $P$ be the operator on $L^2(S)$ with kernel $P(z,w)=D_N\ip zw^N$. It is the orthogonal projection onto the functions $D_N^{1/2}\langle z|_N\psi\rangle$, $\psi\in H_N$. So $P\Phi=\Phi$, and $D_N^{1/2}\langle z|_NV[\xi]\rangle=(P\Phi\xi)(z)$.
Let $n_1=\lfloor N/2\rfloor$, $n_2=\lceil N/2\rceil$ and $p=\frac12D_N(D_{n_1}^{-1}\beta_{n_1}+D_{n_2}^{-1}\beta_{n_2})$. Then $\abs P\le p$, and $\Lambda=\int p(z,w)\dd w\le D_N/D_{n_1}\le2^d$. By \eqref{smooth}
\begin{equation}\label{smoothp}
 \iint p(z,w)\abs{f(z)-f(w)}^2\dd z\dd w\le C\,\frac{m^2}N\,\norm f_2^2\qquad(f\in\mathcal P_m\otimes E,\ m\ge1).
\end{equation}

Let $\psi\in\mathcal P_{5t}\otimes\C^K$. Since $\psi\psi^\dagger\in\mathcal P_{10t}\otimes M_K$ has trace norm $\abs\psi^2$, we get $\norm{\Phi\psi}_2^2=\mu_V(\psi\psi^\dagger)\le2\norm\psi_2^2$. At the point $z$ the function $P\Phi\psi-\Phi\psi$ is
$\int P(z,w)\Phi(w)(\psi(w)-\psi(z))\dd w$. By the Cauchy--Schwarz inequality
\[
 \norm{P\Phi\psi-\Phi\psi}_2^2\le\Lambda\iint p(z,w)\abs{\Phi(w)(\psi(w)-\psi(z))}^2\dd w\dd z=\Lambda\,\mu_V(\Gamma)
\]
with $\Gamma(w)=\int p(z,w)(\psi(w)-\psi(z))(\psi(w)-\psi(z))^\dagger\dd z$. This is a nonnegative element of $\mathcal P_{10t}\otimes M_K$. So $\mu_V(\Gamma)\le2\int\tr\Gamma$, and \eqref{smoothp} gives
$\norm{P\Phi\psi-\Phi\psi}_2\le C\frac t{\sqrt N}\norm\psi_2$.

Now let $a\in\mathcal P_{2t}$ be real and $\xi\in\mathcal P_{3t}\otimes\C^K$. In the same way
\[
 \norm{a\,P\Phi\xi-P\Phi a\xi}_2^2\le\Lambda\,\mu_V(\alpha\,\xi\xi^\dagger),\qquad\alpha(w)=\int p(z,w)(a(z)-a(w))^2\dd z .
\]
Here $\alpha\,\xi\xi^\dagger\in\mathcal P_{10t}\otimes M_K$ has trace norm at most $\alpha\norm\xi_\infty^2$, and $\int\alpha\le C\frac{t^2}N\norm a_2^2$. Together with the previous estimate for $\psi=a\xi$ this yields
\[
 \norm{a\,P\Phi\xi-\Phi a\xi}_2\le C\frac t{\sqrt N}\,\norm a_2\norm\xi_\infty .
\]
Finally $\bra{V[\xi]}Y_{k_x}\ket{V[\xi']}=\langle a_xP\Phi\xi,b_xP\Phi\xi'\rangle$. We replace the two factors by $\Phi a_x\xi$ and $\Phi b_x\xi'$, whose norms are at most $C\norm\xi_\infty$ and $C\norm{\xi'}_\infty$. This gives the terms with $t/\sqrt N$ and $t^2/N$. What remains is
$\langle\Phi a_x\xi,\Phi b_x\xi'\rangle=\mu_V(k_x\xi'\xi^\dagger)$, and $k_x\xi'\xi^\dagger\in\mathcal P_{9t}\otimes M_K$ has trace norm at most $\abs{a_xb_x}\norm\xi_\infty\norm{\xi'}_\infty$.
\end{proof}

\begin{lemma}\label{begin}
For every $\varepsilon>0$ there is a number $C_\varepsilon$, depending on $q$ and $\varepsilon$, such that for $K,m\ge1$ and $N\ge C_\varepsilon K^{1/d}m^2$ there is a linear map $V:\C^K\to H_N$ that is $\varepsilon$-uniform to order $m$.
\end{lemma}
\begin{proof}
We may assume $\varepsilon\le1$. In this proof the constants $C$ do not depend on $\varepsilon$.

\emph{Step 1: simpler test functions.} Let $n\ge C_1m^2$, and let $B$ be the operator with kernel $\beta_n$. By \eqref{repro} $F-BF=\int F(x)(k_x-Bk_x)\dd x$ for $F\in\mathcal P_m\otimes M_K$, and by \eqref{smooth} and the Cauchy--Schwarz inequality
\[
 \norm{k_x-Bk_x}_{L^1}\le\iint\beta_n(y,z)\bigl(\abs{a_x(y)}\abs{b_x(y)-b_x(z)}+\abs{a_x(y)-a_x(z)}\abs{b_x(z)}\bigr)\dd y\dd z\le C\,\frac m{\sqrt n}\le\frac12
\]
if $C_1$ is large enough. So $\int\norm{F-BF}_1\le\frac12\int\norm F_1$. Hence $B$ is invertible on $\mathcal P_m\otimes M_K$, and every $F$ in this space is $F=\int\tilde F(x)\beta_n(x,\cdot)\dd x$ with $\int\|\tilde F\|_1\le2\int\norm F_1$. It follows that
$V$ is $\varepsilon$-uniform to order $m$ if
\begin{equation}\label{test}
 \norm{V^\dagger Y_{\beta_n(x,\cdot)}V-1}\le\varepsilon/2\qquad\text{for all }x\in S .
\end{equation}
We fix $n=\lceil C_1m^2\rceil$.

\emph{Step 2: the points.} The function $\theta(x,y)=\arccos\abs{\ip xy}$ is a metric on the projective space of $\C^q$, and a ball of radius $\theta\le\frac\pi2$ has measure $\sin^{2d}\theta$. We have $\beta_n(x,y)=D_n\cos^{2n}\theta(x,y)$ and $\cos\theta\le e^{-\theta^2/2}$. Let $0<\delta\le\frac12$ and $s_0\ge1$ be numbers
that depend on $q$ and $\varepsilon$ and will be chosen in Step 3. Put $\varrho=\delta/\sqrt n$ and $s=s_0/\sqrt N$, and let
$y_1,\dots,y_J$ be a maximal set of points with mutual distances at least $\varrho$. There is a partition into Borel sets $\Omega_j$ such that every point of $\Omega_j$ has $y_j$ as a nearest point among the $y_i$. Then $\Omega_j$ lies in the ball of radius $\varrho$ about $y_j$. Let $w_j>0$ be its measure.

In the ball of radius $\varrho/4$ about $y_j$ we choose $K$ points $x_{j1},\dots,x_{jK}$ with mutual distances at least $s$. This is possible if $K\sin^{2d}s\le\sin^{2d}\frac\varrho4$, because a maximal set of such points gives a covering by balls of radius $s$. It suffices that $K\le(\varrho/5s)^{2d}$, which holds if
$N\ge25s_0^2\delta^{-2}nK^{1/d}$. Then also $s\le\varrho/2$, and all points $x_{jk}$ have mutual distances at least $s$. Define
\[
 Vu=\sum_{j,k}\sqrt{w_j}\,u_k\ket{x_{jk}}_N .
\]

\emph{Step 3: verification of \eqref{test}.} For a function $g$ let $\operatorname{osc}_rg(y)=\sup\{\abs{g(y')-g(y)}:\theta(y,y')\le r\}$. Since $\abs{\frac{\dd}{\dd\theta}\cos^{2n}\theta}\le2n\theta e^{-n\theta^2/2}$ and $D_n\le Cn^d$,
\begin{equation}\label{osc}
 \int\operatorname{osc}_r\beta_n(x,\cdot)\dd y\le C\,r\sqrt n\qquad(r\sqrt n\le1).
\end{equation}
For an integrable function $h(\theta)\ge0$ let $g(x')=\int\beta_n(x,y)h(\theta(x',y))\dd y$. If $\theta(x',x'')\le r$, a rotation $U\in\mathrm U(q)$ in the plane of $x',x''$ takes $x'$ to a multiple of $x''$ and satisfies $\theta(y,Uy)\le r$ for all $y$. Hence
$\abs{g(x'')-g(x')}\le\int\operatorname{osc}_r\beta_n(x,\cdot)(y)\,h(\theta(x',y))\dd y$. Since the distance from $x_{jk}$ to the points of $\Omega_j$ is at most $2\varrho$, we obtain for each $k$
\begin{equation}\label{riemann}
 \Bigl|\sum_jw_jg(x_{jk})-\int g\Bigr|\le\int\operatorname{osc}_{2\varrho}g\le C\delta\int h(\theta(x',y))\dd y .
\end{equation}

Let $u,u'\in\C^K$ be unit vectors and $Y=Y_{\beta_n(x,\cdot)}$. Expand $\bra{Vu}Y\ket{Vu'}$ in the pairs of points. The pairs of equal points give $\sum_k\bar u_ku'_k\sum_jw_jg(x_{jk})$ with $h=D_N\cos^{2N}\theta$. Here $\int g=\int h=1$, so by \eqref{riemann} this differs from $\ip u{u'}$
by at most $C\delta$.

For two different points $x_{ik},x_{jl}$ with distances $\theta_1,\theta_2$ from $y$ we have $\theta_1^2+\theta_2^2\ge s^2/2$. So
\[
 \abs{\bra{x_{ik}}_NY\ket{x_{jl}}_N}\le D_N\int\beta_n(x,y)\cos^N\theta_1\cos^N\theta_2\dd y\le e^{-s_0^2/8}D_N\int\beta_n(x,y)e^{-N(\theta_1^2+\theta_2^2)/4}\dd y .
\]
We use $2\sqrt{w_iw_j}\,\abs{u_ku'_l}\le w_i\abs{u_k}^2+w_j\abs{u'_l}^2$. Since the points have mutual distances at least $s\ge1/\sqrt N$, the sum of $e^{-N\theta^2/4}$ over all points is at most $C$ for every $y$. So the contribution of the pairs of different points
is at most
\[
 C\,e^{-s_0^2/8}\sum_k\bigl(\abs{u_k}^2+\abs{u'_k}^2\bigr)\sum_jw_jg(x_{jk})\qquad\text{with }h=D_Ne^{-N\theta^2/4}.
\]
Now $\int h\le C$, and by \eqref{riemann} this is at most $C\,e^{-s_0^2/8}$. So \eqref{test} holds if $\delta$ is small and $s_0$ is large enough.
\end{proof}

\begin{proof}[Proof of Theorem \ref{gen}(b)]
Let $\varepsilon>0$ be small, depending on $q$, and $N\ge C_\varepsilon K^{1/d}(10t)^2$. Lemma~\ref{begin} gives a map $V$ that is $\varepsilon$-uniform to order $10t$. Let $k_x$ be as in \eqref{repro} with $m=t$.
For $g\in\mathcal P_{3t}\otimes M_K$ with Hermitian values let
\[
 V_gu=V[(1+g)u],\qquad T_g(x)=V_g^\dagger Y_{k_x}V_g-1\in M_K .
\]
By \eqref{repro}
\begin{equation}\label{rep}
 \mu_{V_g}(F)-\int\tr F\dd z=\int\tr\bigl(F(x)\,T_g(x)\bigr)\dd x\qquad(F\in\mathcal P_t\otimes M_K),
\end{equation}
so $V_g$ satisfies \eqref{goal} if and only if $T_g$ is orthogonal to $\mathcal P_t\otimes M_K$.

Let $\norm g_\infty,\norm{g'}_\infty\le r\le1$ and $h=g'-g$. For unit vectors $u,u'$ Lemma~\ref{product} gives
\begin{align*}
 u^\dagger(T_{g'}(x)-T_g(x))u'&=\bra{V[hu]}Y_{k_x}\ket{V[(1+g')u']}+\bra{V[(1+g)u]}Y_{k_x}\ket{V[hu']}\\
 &=\int k_x\,u^\dagger\bigl(2h+hg'+gh\bigr)u'\dd z+O\bigl(\kappa\norm h_\infty\bigr),\qquad\kappa=\varepsilon+\tfrac t{\sqrt N}+\tfrac{t^2}N .
\end{align*}
Let $Q$ be the operator with the symmetric kernel $k_x(y)$. Since $\int\abs{k_x(y)}\dd y\le2^d$, it is bounded by $2^d$ in the supremum norm. It maps bounded functions to $\mathcal P_{3t}$, and it is the identity on $\mathcal P_t$. We have shown that
\begin{equation}\label{lip}
 T_{g'}-T_g=2Qh+R,\qquad\norm R_\infty\le C(r+\kappa)\norm h_\infty .
\end{equation}

We construct functions $g_j$ and bounded functions $e_j$ with Hermitian values such that $T_{g_j}-e_j$ is orthogonal to $\mathcal P_t\otimes M_K$. Let $g_0=0$ and $e_0=T_0$. Then $\norm{e_0}_\infty\le2^d\varepsilon$ because $V$ is $\varepsilon$-uniform. Let
\[
 g_{j+1}=g_j-\tfrac12Qe_j .
\]
By \eqref{lip} $T_{g_{j+1}}=T_{g_j}-Q^2e_j+R_j$. Here $Q^2e_j-e_j$ is orthogonal to $\mathcal P_t\otimes M_K$, since $Q$ is symmetric and the identity on $\mathcal P_t$. So the condition holds with $e_{j+1}=R_j$, and
$\norm{e_{j+1}}_\infty\le C(r+\kappa)\norm{e_j}_\infty\le\frac12\norm{e_j}_\infty$ if $r$ and $\kappa$ are small enough, depending on $q$. The functions $g_j$ stay in the ball of radius $r$, because $\sum_j\norm{g_{j+1}-g_j}_\infty\le2^{d-1}\sum_j\norm{e_j}_\infty\le4^d\varepsilon\le r$
for small $\varepsilon$. Hence $g_j$ converges uniformly to some $g$, $T_g$ is orthogonal to $\mathcal P_t\otimes M_K$, and $V_g$ satisfies \eqref{goal}. Finally $\kappa$ is small if $\varepsilon$ is small and $C_\varepsilon$ is large, and the condition on $N$ has the form
$K\le c_q(N/t^2)^d$.
\end{proof}

We do not compute $c_q$. For general codes the constants in \cite{vm} do not depend on $q$, if the law is written in a suitable form. We do not know whether this is true for pure codes.

\subsection*{Two-dimensional subspaces of spins}
A linear map $V:\C^K\to\V_N$ has $2K(N+1)$ real parameters. It is an isometry onto a subspace that is anticoherent to order $t$ if it satisfies $K^2(t+1)^2$ real equations, and $\mathrm U(K)$ and the rotations act on the solutions. So one expects solutions if
$2K(N+1)\ge K^2(t+1)^2+K^2+3$. For $K=2$ this means $N\ge(t+1)^2+1$. For $N=(t+1)^2+1$ and $3\le t\le10$ Newton's method did find a solution from one of the first two random starting points. For smaller $N$ it found solutions only in a few cases.

\begin{prop}\label{two}
For each of the following pairs there is a two-dimensional subspace of $\V_N$ that is anticoherent to order $t$:
\[
 (N,t)=(13,3),(26,4),(31,5),(50,6),(65,7),(82,8),(101,9),(122,10).
\]
\end{prop}
\begin{proof}
We identify vectors with forms as in \eqref{form}. For $N=13$ let $f=XY(X^4-Y^4)$ and $h=X^8+14X^4Y^4+Y^8$, and for $N=31$ let $f=XY(X^{10}+11X^5Y^5-Y^{10})$ and $h=X^{20}+Y^{20}-228(X^{15}Y^5-X^5Y^{15})+494X^{10}Y^{10}$. The forms
\[
 f\,\partial_Yh+y\,h\,\partial_Yf\qquad\text{and}\qquad f\,\partial_Xh+y\,h\,\partial_Xf
\]
span a subspace that is invariant under the octahedral or icosahedral group. The Hermitian operators on it form the sum of the trivial and the vector representation of this group. The vector representation occurs in the multipoles of ranks $1,\dots,t$ only for the ranks $1$ and $t$, and there once.
So there are two conditions on $y$. They are satisfied if $\operatorname{Re}y=-\frac{35}{43}$, $\abs y^2=\frac{56}{43}$ for $N=13$ and $\operatorname{Re}y=-\frac{6536}{5337}$, $\abs y^2=\frac{32224}{16011}$ for $N=31$.

For the other pairs the conditions are $4(t+1)^2-2$ real quadratic equations for $4(N+1)$ real numbers, and we use the contraction argument from the proof of Proposition~\ref{new}. The script \code{subspaces.py} checks its hypotheses, and all conditions in the two explicit cases, in exact rational arithmetic.
\end{proof}

The highest order of a two-dimensional subspace that we found in the literature is $5$. Such subspaces come from the binary icosahedral group for spin $30$ and for certain larger spins \cite{pp}, and \cite{cfgh} confirms
that no higher order had been reported by June 2026. For order $2$ there are two-dimensional subspaces for the spins $\frac72$ and $5$ and a numerical three-dimensional one for spin $7$ in \cite[Section V\,B and Appendix E]{scm}, and the question for other spins was raised there. Two papers of He from December 2026 address it.
According to their abstracts two-dimensional subspaces of order $2$ exist for every spin above $5$ \cite{heb}, but not for the spins $4$ and $\frac92$, and $7$ is the smallest spin with a three-dimensional one \cite{hec}. So they do not change the highest known order.

\sect{Formal verification}\label{lean}

The formal development uses Lean and Mathlib 4.37.1. The Lean project, the scripts and the certificates are in the \href{https://github.com/arturfse/math/tree/main/09-spin-order}{project repository}. Fifteen statements are compared with a separate specification that uses only Mathlib notions and the matrices of Section~1.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item Theorem~\ref{exist}, with the constant $256$.
\item The inequality $N\ge D(t)$ of Theorem~\ref{nec}.
\item Equality in Theorem~\ref{nec} occurs if and only if $t\in\{1,2,3,5\}$.
\item A state that attains equality is a rotated multiple of one of the four forms in Section~\ref{grid}.
\item For each $N\ge1$ the largest order exists and satisfies the inequalities of Theorem~\ref{law}.
\item For $q\ge2$ there are $c,C>0$ such that for all $N\ge t\ge1$ the largest dimension $K$ of a subspace of $H_N$ that is anticoherent to order $t$ satisfies
$c\,(N/t^2)^{q-1}-1<K\le C\,(N/t^2)^{q-1}$.
\item The inequality $K\,D_{\lfloor t/2\rfloor}^2\le D_N$ of Theorem~\ref{gen}(a).
\item Theorem~\ref{asy} in both forms, where $\jj$ is the first positive zero of the power series of $J_1$ and $3.8317<\jj<3.8318$.
\item Theorem~\ref{gen} for projections, with condition \eqref{pure} as it stands.
\item Theorem~\ref{finite}, and the existence of the smallest zero $y_k>0$. The polynomials $R_r$ are given by \eqref{rec}.
\item Proposition~\ref{excl}(a) and (b).
\item The states of Proposition~\ref{new}.
\item The exact value of $t(N)$ for $N\le8$ and $N=10,11,12,13,14,16,17,18,20,24,26,30,32$.
\item Proposition~\ref{two}, for projections as in \eqref{pure}.
\item The existence of a spherical $6$-design with $29$ distinct points, a known result of Li \cite{li}. The average over the sphere is the integral with respect to the surface measure.
\end{enumerate}
In (6) and (7) a subspace is given by an orthonormal basis $\psi_1,\dots,\psi_K$ that consists of symmetric tensors, and \eqref{pure} is replaced by the equivalent condition that the partial trace of $\ket{\psi_l}\bra{\psi_k}$ over all but $t$ factors
is $\delta_{kl}P_t/D_t$, where $P_t$ is the projection onto $\Sym^t(\C^q)$.

Comparator accepted all fifteen with six kernel checks and rejected fourteen altered specifications: the constant $255$, the bound $D(t)+1$, a wrong equality order, the growth constant $1/15$, the exponent $q$ in (6) and in (9), $\lfloor t/2\rfloor+1$ in (7), the constant $\jj/3$ in (8), the factor $t+2$ in place of $t+1$ in (10),
the pair $(5,1)$ in (11), the pair $(59,10)$ in (12), $t(32)=8$ in (13), the pair $(122,11)$ in (14), and polynomials of degree $7$ in (15).
The only axioms are propositional extensionality, classical choice and quotient soundness.

The formal proof of Theorem~\ref{exist} follows Sections~\ref{sym}--\ref{fix} with the same intervals and numerical constants. Coherent states are indexed by the group $\mathrm U(2)$ with Haar measure. Lemma~\ref{basic}(a) enters only in
the direction that is needed, and instead of (d) the formal proof shows the weaker estimate with $4t^2/(N+2)$ from a Bernstein inequality in the mean. Hahn--Banach is replaced by a separation theorem in finite dimension. The formal proof of Theorem~\ref{nec} follows
Section~\ref{grid}, but it derives \eqref{unif} by expanding the moments to second order in the direction.

The formal proof of Theorem~\ref{gen} follows Section~\ref{many}. The statements on uniform maps are proved for a compact group with an overlap function and then applied to $\mathrm U(q)$. Irreducibility is not used. It is replaced by the fact that a polynomial
in $z$ and $\bar z$ with $F(z,\bar z)=0$ for all $z\in\C^q$ is zero. The passage from \eqref{goal} to partial traces is a count of permutations.

Theorem~\ref{asy} follows in the formal proof from a stronger statement: for all large $N$ every state of order $t$ satisfies $t<1.90495\sqrt N$. For a pure state the partial traces to $j$ and to $N-j$ factors have the same purity. In terms of the numbers $A_r$ of Section~\ref{lev}
this is one linear relation for each $j$, and its weights tend to Gaussians in $r/\sqrt N$. A combination of eight such relations contradicts order $t$. The sign of its weights reduces to the sign of a polynomial of degree $126$ with integer coefficients on an interval.

In the formal proof of Theorem~\ref{finite} Schur's lemma is replaced by an identity. For a unit vector $\psi$ the matrix $\frac{2i+1}{N+1}\sum_rR_i(r)\rho_r$ is the Gram matrix of the rank $i$ components of the operators $\ket a\bra\psi$. Hence $\sum_rR_i(r)R_j(r)A_r\ge0$, and
$(2i+1)\sum_rR_i(r)^2A_r\ge1$ for $i=j$. These inequalities suffice.

The formal proof of Proposition~\ref{excl}(a) has its own certificates. They use \eqref{ineq} for operators on $\V_N$ and, for $(14,5)$ and $(28,8)$, on $\V_{13}$ and $\V_{26}$. The states and subspaces of Propositions~\ref{new} and \ref{two} are certified again with integer data, by the contraction argument
for vectors whose levels lie in one residue class, or exactly in a field with two square roots. In the subspaces the second vector is, up to signs, the image of the first under $a\mapsto N-a$. All these checks are evaluated by the kernel, and no compiled code is trusted.

The formal proof of Proposition~\ref{excl}(b) uses the certificates of Section~\ref{small} with three copies in a form without $6j$ symbols. Let $a_s=(1,s)$ and write $\psi=\sum_{s=0}^Nc_s\,a_s^{\otimes N}$. Then $x_{A,J}$ and $y_{A,K}$ are finite sums of couplings of powers of vectors in $\C^2$.
Up to a common factor, the inner product of two such couplings is a polynomial in two variables, and its coefficients are products of binomial coefficients. So \eqref{three} becomes one identity between polynomials in one variable for every pair $A,B$. The relations $T_JX_J=X_J$ and $r^{\mathsf T}Y_K=0$
follow from identities between homogeneous polynomials of degree $\frac{3N}2-J$ or $\frac{3N}2-K$ in two variables. All these polynomials have integer coefficients with known bounds, and each identity is checked by the values at one power of two. Because of $T_JX_J=X_J$ only a basis of the symmetric couplings
is needed for the matrix $D_J$. It has at most seven elements for $N\le36$, and the sign is shown by an approximate Cholesky factor and diagonal dominance.
\begin{center}
\small\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}p{.37\linewidth}p{.58\linewidth}@{}}\toprule
Claim & Verification\\\midrule
Theorems~\ref{law}, \ref{exist}, \ref{nec}, \ref{asy}, \ref{gen} and \ref{finite} & Lean and Comparator\\
Propositions~\ref{excl}(a), (b), \ref{new} and \ref{two} & Lean and Comparator, exact arithmetic\\
Proposition~\ref{excl}(c) & Program in exact integer arithmetic, not in Lean\\
Table~\ref{tab}, the values of $N$ in (13) & Lean and Comparator\\
Table~\ref{tab}, $N=21,27,28,29,31$ & Both ends of the range in Lean, from (11) and (12)\\
Table~\ref{tab}, $N=9,15,19,22,23,25$ & Lower bound in Lean, upper bound only by that program\\
A $6$-design with $29$ points & Known \cite{li}, proved again in Lean\\
$N=29$, table in Section~\ref{fix} & Floating-point computation\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Methodology and contact.}
AI assistants (Claude Opus, Anthropic, and Codex, OpenAI) developed the proofs, wrote the manuscript, the programs and the Lean code, and ran the checks. The coordinator selected the problem and has not
verified the proofs. There has been no independent human review.

\smallskip
\noindent\emph{Project coordination and correspondence:} Artur Arslanov
(\href{https://github.com/arturfse}{\texttt{github.com/arturfse}})

\end{document}